\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amsfonts, amssymb, amsthm}
  \usepackage{paralist}
  \usepackage{graphics} 
  \usepackage{epsfig} 
\usepackage{graphicx}  \usepackage{epstopdf}
 \usepackage[colorlinks=true]{hyperref}
\hypersetup{urlcolor=blue, citecolor=red}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}{Corollary}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\def\pmod #1{\ ({\rm{mod}}\ #1)}
\def\ch{\mathrm{ch}}
\newcommand{\cO}{\mathcal O}
\newcommand{\m}{\mathfrak m}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\N}{\operatorname{N}}

\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\def\bg{\bigg}
\def\({\bg(}
\def\){\bg)}
\def\t{\text}

\def\mo{{\rm{mod}\ }}
\def\pmod#1{\ (\mo\ #1)}

\def\sm{\setminus}

\def\Ack{\medskip\noindent {\bf Acknowledgments}}

\begin{document}
\hbox{Preprint}
\medskip

\title[$\Q\sm\Z$ is diophantine over $\Q$ with $4$ unknowns]
      {$\Q\sm\Z$ is diophantine over $\Q$ with $4$ unknowns}
\author[Zhi-Wei Sun]{Zhi-Wei Sun$^\star$}



\address{School of Mathematics, Nanjing
University, Nanjing 210093, People's Republic of China}
\email{zwsun@nju.edu.cn}

\keywords{Undecidability, definability, diophantine sets, Hilbert's tenth problem, global fields.
\newline \indent 2020 {\it Mathematics Subject Classification}. Primary 11U05, 03D35, 11S15; Secondary 03D25, 11D99.
\newline \indent
$^\star$ Supported by the National Natural Science Foundation of China (grant no. 12371004).}

\begin{abstract}
We give an explicit polynomial $H\in\Z[x,y_1,y_2,y_3,y_4]$
of total degree $12$ such that, for every $x\in\Q$ we have
$$ x\notin\Z\iff\exists y_1,y_2,y_3,y_4\in\Q\,
 [H(x,y_1,y_2,y_3,y_4)=0].$$
More generally, every ring of $S$-integers of a global field has a
universal definition with four quantified variables, improving Daans'
ten-variable bound. Our diophantine representation of $\mathbb Q\setminus \mathbb Z$
over $\Q$ with four unknowns and integer coefficients, together with a recent result of Sun and Xie, yields that
there is no algorithm to decide for any polynomial $P(x_1,x_2,x_3,x_4,y_1,y_2,y_3,y_4)$ with integer coefficients whether 
$$\forall x_1,x_2,x_3,x_4\in\mathbb Q\exists y_1,\ldots,y_4\in\mathbb Q\,[P(x_1,x_2,x_3,x_4,y_1,y_2,y_3,y_4)=0].$$
\end{abstract}
\maketitle


\section{Introduction}

Hilbert's Tenth Problem over a ring $R$ asks for an algorithm to determine
whether a given polynomial equation over $R$ has a solution in $R$.
In 1970, Matiyasevich \cite{M70} proved that no such algorithm exists over $\Z$.
Recently, Sun and Xie \cite{SunXie} showed further that there is no algorithm to decide for any polynomial equation $P(x_1,\ldots,x_{5})=0$ with integer coefficients whether it has integer solutions.

In 1949, Robinson \cite{R49}
proved that $\Z$ is definable in the field $\Q$ of rational numbers and thus the first-order theory of
$\Q$ is undecidable.  In 2009, Poonen \cite{Po} gave a universal-existential
definition of $\Z$ in $\Q$.  Koenigsmann \cite{K} subsequently proved
that $\Q\sm\Z$ is diophantine over $\Q$. Only recently
Hilbert's Tenth Problem over $\Q$ was proved to be undecidable by OpenAI.
Sun \cite{S27} proved further that there is no algorithm to decide for any polynomial equation $P(x_1,\ldots,x_{27})=0$ with integer coefficients whether it has solutions with $x_1,\ldots,x_{27}\in\Q$.

For a field $K$, we say that $D\subseteq K$ is {\it diophantine over $K$ with
$n$ unknowns} if there is a polynomial $P\in K[X,Y_1,\ldots,Y_n]$ such that for any $x\in K$ we have
\[
 x\in D\iff\exists y_1,\ldots,y_n\in K\,
 [P(x,y_1,\ldots,y_n)=0].
\]
 The number of
unknowns in a diophantine definition of $\Q\sm\Z$ was reduced by
Daans \cite{Daans2021}, Zhang and Sun \cite{ZS2022}, and Daans
\cite{Daans2024}.  The last paper obtained a definition with ten
unknowns and extended the result to global fields.

Let $K$ be a global field (which is a number field or a function field
of one variable over a finite field), and let $V_K$ be its
nonarchimedean discrete valuations, normalized to have value group $\Z$.
For $v\in V_K$, write $K_v$, $\cO_v$, $\m_v$, and $\kappa_v$ for the
completion, valuation ring, maximal ideal, and residue field, respectively.
We also use $\cO_v$ and $\m_v$ for their intersections with $K$.
For finite $S_0\subseteq V_K$, put
\[
 \cO_{S_0}=\bigcap_{v\in V_K\sm S_0}\cO_v.
\]

Now, we state our main results.

\begin{theorem}\label{thm:main}
Let $K$ be a global field, and let $S_0$ be a finite subset of $V_K$. Then,
there is a polynomial $F\in K[X,Y_1,Y_2,Y_3,Y_4]$ such that, for every $x\in K$ we have
\[
 x\in\cO_{S_0}\iff\forall y_1,y_2,y_3,y_4\in K\,
 [F(x,y_1,\ldots,y_4)\ne0].
\]
\end{theorem}

For $K=\Q$, we can give the polynomial explicitly. Namely, we have the following theorem.

\begin{theorem}\label{thm:q-four}
Put
\[
 d=1+2t^2,\ A_0=d^2+4(d+2t)^2,\ U=s^2-ds-9(d+2t)^2,
\]
and define
\begin{equation}\label{eq:q4-polynomials}
 \begin{split}
 P(x,s,t,y,z)&=U\bigl(y^2-A_0z^2+A_0(2x+1)^2+2d^2\bigr)-4d^4,\\
 H(x,s,t,y,z)&=P(x,s,t,y,z)(7+8x^2-s^2-t^2-y^2).
 \end{split}
\end{equation}
Then $\deg H=12$, and, for every $x\in\Q$ we have
\[
 x\notin\Z\iff\exists s,t,y,z\in\Q\,
 [H(x,s,t,y,z)=0].
\]
\end{theorem}

Combining Theorem~\ref{thm:q-four} with \cite[Theorem~1.1]{SunXie},
we obtain the following consequence whose proof will be given in
Section~\ref{sec:mixed-prefix}.

\begin{corollary}\label{cor:mixed-prefix}
There is no algorithm to decide, for an arbitrary
$G\in\Z[X_1,X_2,X_3,X_4,Y_1,Y_2,Y_3,Y_4]$, whether
\[
 \forall x_1,x_2,x_3,x_4\in\Q\ \exists y_1,y_2,y_3,y_4\in\Q\,
 [G(x_1,x_2,x_3,x_4,y_1,y_2,y_3,y_4)=0].
\]
\end{corollary}

We prove Theorem~\ref{thm:main} separately in the two characteristic
ranges. In characteristic different from $2$, we fix a nondyadic
place $v_0$ and $\pi\in K$ with $v_0(\pi)=1$. The quadratic extension
in our parameter family is unramified quadratic at $v_0$ and split
at every prescribed exceptional place, for every parameter value.
A norm identity gives a quartic Ch\^atelet surface with two irreducible
quadratic factors. A single quaternion class generates the Brauer group
modulo constants in characteristic zero, and the $2$-primary quotient
in odd characteristic. The local invariant at a pole of the input
compensates for the invariant at $v_0$. Over number fields we apply
Colliot-Th\'el\`ene, Sansuc and Swinnerton-Dyer
\cite{CTSSD87I,CTSSD87II}. Over global function fields of odd
characteristic, Tian's theorem \cite{Tian2025} supplies an odd-degree
zero-cycle; descent for two quadratic forms \cite{EKM2008} gives a rational
point, and an explicit norm calculation gives an affine rational point. This gives two parameter variables and two norm coordinates.

In characteristic $2$, we use the quaternion notation of
Section~\ref{sec:char2-four} and fix a nonsquare second slot $\pi$.
The identity
\[
 \left[\frac{\eta t}{t^2+\pi},\pi\right)
 \simeq
 \left[\frac{\eta^2}{\pi},t^2+\pi\right)
\]
provides a one-parameter family in a prescribed relative Brauer group.
We let $\eta$ depend polynomially on the free input $x$. Weak
approximation on a smooth quadric then selects a quaternion ramified
at a fixed place and a pole of $x$, with the required leading
coefficient at that pole. A quadratic-embedding equation has three
coordinates. 

We use \cite[Proposition~2.2 and Corollary~2.4]{Daans2024} to eliminate
rational-function terms and represent an existential formula with at
least one quantified variable by a single polynomial equation, without
increasing the number of quantified variables. These results apply
to global fields. A finite union of sets defined by polynomial
equations in the same tuple of witnesses is defined by the product
of those polynomials.

For a quadratic \'etale algebra $E/K$, put $E_v=E\otimes_KK_v$.
The norm from a split quadratic algebra is surjective. If $E_v/K_v$
is unramified quadratic, then
\[
 \N_{E_v/K_v}(E_v^\times)
 =\{b\in K_v^\times:v(b)\in2\Z\};
\]
in particular, every unit is a norm. We use these local norm facts
and the local invariant formula for quaternion algebras as in
\cite{GilleSzamuely,SerreLocalFields}.

We will study the two cases of Theorem~\ref{thm:main} in Sections~\ref{sec:global-four} and
\ref{sec:char2-four}, and obtain the explicit polynomial over $\Q$ in 
Section~\ref{sec:q-four}.

\section{Four unknowns in characteristic different from 2}\label{sec:global-four}
\setcounter{equation}{0}

Throughout this section, $K$ is a global field with $\ch(K)\ne2$.
We write
$\operatorname{Br}X$ for the Brauer group of a smooth variety $X$,
$(A,B)$ for a quaternion Brauer class, and $\operatorname{inv}_v$ for
the local invariant at a place $v$ of $K$.  For
$E=K(\eta_A)$ with $\eta_A^2=A\notin K^{\times2}$, write
\[
 \N_E(y+z\eta_A)=y^2-Az^2.
\]
At a completion where $A$ is a square, this is the norm of the split
quadratic algebra.  We use the local norm criteria and Hilbert
reciprocity as in \cite{GilleSzamuely,SerreLocalFields}.

\subsection{A Brauer-group calculation}

\begin{lemma}\label{lem:chatelet-brauer}
Let $k$ be a field of characteristic different from $2$, let
$A\in k^\times\sm k^{\times2}$, and let $f,g\in k[T]$ be coprime
irreducible quadratic polynomials.  Let $X$ be a smooth projective
Ch\^atelet model of
\[
 Y^2-AZ^2=f(T)g(T).
\]
Then $\beta=(A,f(T))$ extends to $\operatorname{Br}X$.  Its image generates
\[
 \begin{cases}
 \operatorname{Br}X/\operatorname{Im}(\operatorname{Br}k)&\t{if}\ \ch(k)=0,\\[1ex]
 \operatorname{Br}X[2^\infty]/
 \operatorname{Im}(\operatorname{Br}k[2^\infty])&\t{if}\ \ch(k)>0,
 \end{cases}
\]
where $[2^\infty]$ denotes the subgroup annihilated by powers of $2$.
\end{lemma}

\begin{proof}
We use the Brauer group of a conic, the residue criterion for an
unramified class on a smooth variety, and the Faddeev residue sequence;
see \cite{GilleSzamuely}.  By birational invariance, we may work on the
standard smooth projective conic-bundle model, using the $2$-primary
Brauer group in positive characteristic.  This model has two degenerate
closed fibres, corresponding to $f$ and $g$, and a smooth fibre at
infinity.  The latter assertion follows from the nonzero leading
coefficient of $fg$.

Take $\alpha\in\operatorname{Br}X$ in characteristic zero, or
$\alpha\in\operatorname{Br}X[2^\infty]$ in positive characteristic.
Its restriction to the generic
conic lifts to $\gamma\in\operatorname{Br}k(T)$, since the Brauer group
of a smooth conic is a quotient of the Brauer group of its base field.
Indeed, the geometric Picard group is $\Z$ with trivial Galois action,
its first Galois cohomology vanishes, and the geometric Brauer group
vanishes, so the Hochschild--Serre sequence gives this surjectivity.
In positive characteristic, replace $\gamma$ by its $2$-primary
component; its image is still $\alpha$.

At a smooth closed fibre, the residue of $\gamma$ is zero: the fibre
is geometrically integral, its function field is a regular extension
of the residue field, and restriction of one-dimensional Galois
characters is injective.  At a degenerate closed fibre with residue
field $\kappa$, its components have multiplicity one and constant
field $\kappa(\sqrt A)$.  Hence the residue lies in
\[
 \ker\bigl(H^1(\kappa,\Lambda)\longrightarrow
 H^1(\kappa(\sqrt A),\Lambda)\bigr),
\]
where $\Lambda=\Q/\Z$ in characteristic zero and
$\Lambda=\Q_2/\Z_2$ in positive characteristic.
This kernel is zero when $A$ is a square in $\kappa$; otherwise it is
generated by the quadratic character of $A$.  Thus subtracting suitable
classes
\[
 \varepsilon_1(A,f)+\varepsilon_2(A,g)\ \ \t{with}\ \ 
  \varepsilon_1,\varepsilon_2\in\{0,1\},
\]
removes all finite residues.  The residue at infinity vanishes for
$\gamma$, because that fibre is smooth, and for both symbols, because
$f$ and $g$ have even degree.  The Faddeev sequence then shows that
the remaining class comes from $\operatorname{Br}k$, or from its
$2$-primary part in positive characteristic.  Here
$\operatorname{Br}k\longrightarrow\operatorname{Br}k(T)$ is injective.

The same residue calculation shows that $(A,f)$ and $(A,g)$ are
unramified along every vertical divisor of $X$.  Along a horizontal
divisor, each nonzero function from $k(T)$ is a unit at the generic
point, so these symbols have no residue there either.  Hence they
extend to $\operatorname{Br}X$.  The defining norm equation gives
\[
 (A,f)+(A,g)=0
 \quad\hbox{in }\operatorname{Br}X.
\]
Modulo constant classes, a single generator therefore suffices.
\end{proof}

\begin{lemma}\label{lem:chatelet-global-point}
Let $K$ be a global field of characteristic different from $2$, and let
$A\in K^\times\sm K^{\times2}$. Let $f_1,f_2\in K[T]$ be coprime
irreducible quadratic polynomials with $f_1f_2$ separable.
Let $X$ be the smooth projective conic-bundle model of
\[
 Y^2-AZ^2=f_1(T)f_2(T),
\]
and put $\beta=(A,f_1(T))\in\operatorname{Br}(X)$.
If there are points $P_v\in X(K_v)$ satisfying
\[
 \sum_v\operatorname{inv}_v\beta(P_v)=0,
\]
then the displayed affine surface has a $K$-point.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:chatelet-brauer} shows that $\beta$ generates
$\operatorname{Br}(X)/\operatorname{Im}\operatorname{Br}(K)$ in
characteristic zero, and generates its $2$-primary analogue in odd
characteristic.  Since $X$ is projective, $(P_v)_v$ is an adelic point.
Global reciprocity therefore makes it orthogonal to the full Brauer
group in characteristic zero and to $\operatorname{Br}(X)[2^\infty]$ in
odd characteristic.

Write
\[
 f_1(T)f_2(T)=p_4T^4+p_3T^3+p_2T^2+p_1T+p_0
 \ \ \t{with}\ p_4\ne0.
\]

If $K$ is a number field, the Hasse principle modulo the
Brauer--Manin obstruction for Ch\^atelet surfaces
\cite[Theorem~8.11(a)]{CTSSD87II} gives $X(K)\ne\varnothing$.

Suppose that $K$ is a global function field. The surface $X$ becomes
rational over $K(\sqrt A)$, so it is geometrically rational.
Applying \cite[Theorem~1.4 with $\ell=2$]{Tian2025}
to the degree-one local zero-cycles $[P_v]$, we see that there is a zero-cycle of
odd degree on $X$.

Consider the intersection $Z_0\subset\mathbb P^4_K$ defined by
\[
 UW=T^2\ \ \t{and}\ \ 
 Y^2-AZ^2=p_4U^2+p_3UT+p_2T^2+p_1TW+p_0W^2.
\]
The chart $W\ne0$ is the displayed affine surface; the chart $U\ne0$
is its reciprocal chart. Both are smooth because $f_1f_2$ is separable.
The geometric singular locus consists of the conjugate pair
\[
 [0:0:0:\sqrt A:1],\qquad[0:0:0:-\sqrt A:1].
\]
Each is an ordinary double point: the second equation has a nonzero
$Y$-derivative, and the remaining tangent cone is $UW-T^2=0$.
The standard conic-bundle model has a proper birational
morphism $\rho:X\longrightarrow Z_0$, given on its two charts by
\[
 \begin{aligned}
 \rho(T,[Y:Z:R])&=[T^2R:TR:R:Y:Z],\\
 \rho(s,[Y':Z':R])&=[R:sR:s^2R:Y':Z'].
 \end{aligned}
\]
Here $s=T^{-1}$, $Y'=s^2Y$, and $Z'=s^2Z$ on the overlap.
It contracts the two conjugate sections $R=0$ to the displayed nodes
and is an isomorphism away from them.
Thus $\rho$ sends the zero-cycle on $X$ to a zero-cycle of odd degree
on $Z_0$.

At least one closed point in this zero-cycle has odd degree.
The odd-degree theorem for arbitrary pairs of quadratic forms
\cite[Corollary~18.7]{EKM2008} therefore gives $Z_0(K)\ne\varnothing$;
it has no smoothness hypothesis on their intersection.
Since $A$ is nonsquare, $Z_0$ has no singular $K$-point, and hence a point
of $Z_0(K)$ lifts to $X(K)$.

In either case $X(K)\ne\varnothing$. Choose a point of $X(K)$.
If it lies in the displayed affine open, the conclusion follows.
Suppose otherwise. In the fibre coordinates $[Y:Z:R]$ of the
conic-bundle model, the locus $R=0$ has no $K$-point, since $A$ is
nonsquare. Thus our point lies over $T=\infty$, where
\[
 Y_\infty^2-AZ_\infty^2=p_4R_\infty^2\ \ \t{with}\ \  R_\infty\ne0.
\]
Thus $p_4$ is a norm from $K(\sqrt A)$. Dividing the norm coordinates
by an element of norm $p_4$, it suffices to solve
\[
 y^2-Az^2=T^4+b_3T^3+b_2T^2+b_1T+b_0,
 \qquad b_i=p_i/p_4\quad(0\le i\le3).
\]
Put
\[
 u=\frac{b_2-b_3^2/4+A}{2},
 \qquad L(\lambda)=b_3u-2A\lambda-b_1.
\]
Since $2A\ne0$, choose $\lambda\in K$ with $L(\lambda)\ne0$, and set
\[
 T=\frac{b_0-u^2+A\lambda^2}{L(\lambda)},\qquad
 y=T^2+\frac{b_3}{2}T+u,\qquad z=T+\lambda.
\]
Direct expansion gives
\[
 y^2-Az^2-(T^4+b_3T^3+b_2T^2+b_1T+b_0)
 =L(\lambda)T+u^2-A\lambda^2-b_0=0.
\]
Multiplying the norm coordinates back gives the required affine point.
\end{proof}

\subsection{Fixed constants and the parameter family}

Fix a finite $S_0\subseteq V_K$.  Choose a nondyadic place
$v_0\notin S_0$ and an element $\pi\in K$ such that
\begin{equation}\label{eq:nf4-prime}
 v_0(\pi)=1.
\end{equation}
Such an element exists by weak approximation.
Put
\begin{equation}\label{eq:nf4-constants}
 c=\frac{1+\pi}{1-\pi},\qquad r=\frac1{1-\pi},
 \qquad h=\frac{c^2-1}{4}=\pi r^2.
\end{equation}
These constants are nonzero, $c\ne\pm1$, and
\[
 c\equiv1\pmod{\m_{v_0}},\qquad v_0(h)=1,
 \qquad \pi h=(\pi r)^2\in K^{\times2}.
\]

Choose a finite set $C\subseteq V_K\sm\{v_0\}$ containing $S_0$, all
dyadic places, all zeros and poles of $\pi,c,h$ other than $v_0$,
and all remaining places with residue field of cardinality at most
$5$.  Thus, outside $C\cup\{v_0\}$, the residue characteristic is
odd and $\pi,c,h$ are units.

For every finite field there is a nonzero element $u$ for which
$T^2-T-u^2$ is irreducible.  In characteristic $2$, choose $u$ with
absolute trace one.  In odd characteristic, the elementary identity
\[
 \sum_{u\in\F_q}\chi(1+4u^2)=-1
\]
where $\chi$ is the quadratic character with $\chi(0)=0$, shows
that a nonsquare value occurs.  Weak approximation therefore
allows us to choose $u\in K$ such that
\[
 d(T)=T^2-T-u^2
\]
has irreducible reduction at every place in $C\cup\{v_0\}$.
In particular, $u$ is a unit at these places and $d$ has no root in $K$.
For every $t\in K$, we have
\begin{equation}\label{eq:nf4-bounded-ratio}
 \frac{t}{d(t)}\in\cO_v
 \qquad(v\in C\cup\{v_0\}).
\end{equation}
Indeed, if $v(t)\ge0$, the denominator is a unit; if $v(t)<0$, then
$v(d(t))=2v(t)$ and $v(t/d(t))=-v(t)>0$.

Choose $a_0\in K$ such that $T^2-T-a_0^2$ has irreducible reduction
at $v_0$ and $v(a_0)>0$ for every $v\in C$.  Choose a nonzero
$\eta\in K$ with
\[
 v(\eta)>0\qquad(v\in C\cup\{v_0\}),
\]
subject also to the finite exclusions specified below.  Define
\begin{equation}\label{eq:nf4-family}
 n(T)=a_0d(T)+\eta T,\qquad
 a(t)=\frac{n(t)}{d(t)},\qquad A(t)=1+4a(t)^2.
\end{equation}
By \eqref{eq:nf4-bounded-ratio}, for every $t\in K$ the extension
$K_{v_0}(\sqrt{A(t)})/K_{v_0}$ is unramified quadratic, whereas
$A(t)$ is a square in $K_v$ for every $v\in C$.  At a dyadic place,
the latter assertion follows from
\[
 v(A(t)-1)=2v(2)+2v(a(t))>2v(2)
\]
and Hensel's lemma.  At the remaining places of $C$, it follows from
$A(t)\in1+\m_v$.  Moreover, since $c\equiv1\pmod{\m_{v_0}}$,
$T^2-T-c^2a(t)^2$ also has irreducible reduction at $v_0$.

We choose $\eta$ so that
\begin{equation}\label{eq:nf4-target-polynomials}
 F_0(T)=d(T)^2+4n(T)^2\ \ \t{and}\ \ 
 G_0(T)=d(T)^2+4c^2n(T)^2
\end{equation}
are coprime separable quartics.  Here is an explicit verification that
only finitely many values of $\eta$ must be excluded.  Over an
algebraic closure, put
\[
 \mathcal Z=
 \left\{\frac{\sqrt{-1}}2,-\frac{\sqrt{-1}}2,
       \frac{\sqrt{-1}}{2c},-\frac{\sqrt{-1}}{2c}\right\}.
\]
These four elements are distinct, and $a_0\ne\zeta$ for every
$\zeta\in\mathcal Z$, by the reductions at $v_0$.  The two quartics
factor into the four quadratic polynomials
\[
 n(T)-\zeta d(T)
 =(a_0-\zeta)T^2+\bigl(\eta-a_0+\zeta\bigr)T
       -(a_0-\zeta)u^2.
\]
Their discriminants are
\[
 (\eta-a_0+\zeta)^2+4u^2(a_0-\zeta)^2,
\]
which are nonzero polynomials in $\eta$.  Avoid their finitely many
zeros.  Also $d$ and $n$ have no common root, since $u\eta\ne0$.
Thus the four quadratic factors have no common roots with one another,
and \eqref{eq:nf4-target-polynomials} has the required properties.
The local conditions on $\eta$ form a nonempty open set, so weak
approximation permits these finite exclusions.

Finally, choose a finite set $S_1\supseteq C\cup\{v_0\}$ containing
all places with residue field of cardinality at most $256$, all
denominator places of the coefficients of $d,n,F_0,G_0$, and all
places where $F_0,G_0$ fail to reduce to coprime separable quartics.
All these constants and finite sets are fixed independently of the
free input.

\begin{lemma}\label{lem:nf4-target}
For every $w\notin S_1$, there exist $t\in K$ and $T_w\in K_w$ such
that $A(t)$ is a nonsquare unit at $w$ and
\[
 w\bigl(T_w^2-T_w-c^2a(t)^2\bigr)=1.
\]
\end{lemma}

\begin{proof}
Write $q=|\kappa_w|>256$ and let $\chi$ be the quadratic character of
$\kappa_w$, extended by $\chi(0)=0$.  The character-sum estimate
\cite[Theorem~5.41]{LidlNiederreiter}, applied to $F_0,G_0,F_0G_0$,
gives the respective bounds $3\sqrt q$, $3\sqrt q$, and $7\sqrt q$.
Consequently, the number of $\bar t\in\kappa_w$ for which
\[
 \chi(F_0(\bar t))=-1\ \ \t{and}\ \ \chi(G_0(\bar t))=1
\]
is at least
\[
 \frac{q-13\sqrt q-16}{4}>0.
\]
The term $16$ accounts for at most eight zeros of $F_0G_0$, each
contributing at most $1/2$ to the usual weighted character count.
For such a $\bar t$, we have $d(\bar t)n(\bar t)\ne0$, since otherwise
$F_0(\bar t)$ would be a square.  Lift it to $t\in K$.  Then $A(t)$
is a nonsquare unit and $1+4c^2a(t)^2$ is a nonzero square unit at
$w$.  The polynomial $T^2-T-c^2a(t)^2$ therefore has a simple root in
$K_w$.  Moving from that root by an element of valuation one gives
the required $T_w$.
\end{proof}

\subsection{The four-variable equation and its soundness}

For $t,T\in K$, use $a=a(t)$ and $A=A(t)$ from
\eqref{eq:nf4-family}, and put
\[
 \begin{gathered}
 V=T^2-T-c^2a^2,\qquad B=\pi V,\\
 \ell=1+\pi x,\qquad M=A\ell^2+\pi,
 \qquad K_* =\frac{\pi(V-h)}{AV}.
 \end{gathered}
\]
For every $t,T\in K$, we have $A\ne0$ and $V\ne0$, by irreducibility
at $v_0$.  For $E=K(\eta_A)$ with $\eta_A^2=A$, direct calculation gives
\begin{equation}\label{eq:nf4-norm-identities}
 \begin{gathered}
 \N_E(2a+\eta_A)=-1,\qquad \N_E(A+2a\eta_A)=A,\\
 \N_E((2T-1)+c\eta_A)=4(V-h),\\
 \frac{K_*}{B}
 =\N_E\left(\frac{(2T-1)+c\eta_A}{2V(A+2a\eta_A)}\right).
 \end{gathered}
\end{equation}
In particular, $V-h\ne0$, and $K_*$ and $B$ have the same local norm
coset at every place.

We use the equation
\begin{equation}\label{eq:nf4-core}
 V\bigl(y^2-Az^2+M\bigr)=\pi h.
\end{equation}
Its quantified variables are exactly $t,T,y,z$.  Since
\[
 \ell^2+K_* =\frac{MV-\pi h}{AV},
\]
multiplication in $E$ by $\eta_A$ shows that
\eqref{eq:nf4-core} is equivalent to the assertion that
$\ell^2+K_*$ is an $E$-norm.  The invertible $K$-linear transformation
\[
 Y+Z\eta_A=V(2a+\eta_A)(y+z\eta_A)
\]
multiplies the norm by $-V^2$ and transforms \eqref{eq:nf4-core}
into the equivalent equation
\begin{equation}\label{eq:nf4-surface}
 Y^2-AZ^2=V(MV-\pi h).
\end{equation}
All these two-coordinate transformations are invertible.

\begin{lemma}\label{lem:nf4-soundness}
If $x\in\cO_{S_0}$, equation \eqref{eq:nf4-core} has no solution in
$K^4$.
\end{lemma}

\begin{proof}
For every $t,T\in K$, the quaternion algebra $Q=(A,B)$ is ramified
at $v_0$.  Indeed, $E_{v_0}/K_{v_0}$ is unramified quadratic and
$v_0(V)$ is even: it is zero for integral $T$ and equals $2v_0(T)$
otherwise.  Thus $v_0(B)=1+v_0(V)$ is odd.  The algebra $Q$ is split
at every place in $C$ and every archimedean place, since $A$ is a
square at $C$ and $A=1+4a^2>0$ at real places.  Hilbert reciprocity
therefore supplies a ramified finite place
$q\notin C\cup\{v_0\}$.

At $q$, the residue characteristic is odd and $\pi,c,h$ are units.
Ramification forces $q(a)=0$: otherwise $A$ is a square, by Hensel's
lemma applied to $1+4a^2$ or to $1+(2a)^{-2}$.
Put $k=q(A)\ge0$ and $j=q(V)$.  If $j>0$, then
$q(K_*)=-k-j<0$.  If $j=0$, ramification forces $k>0$; also $V-h$
is a unit, since otherwise
\[
 B=\pi h(V/h)\in K_q^{\times2}
\]
by \eqref{eq:nf4-constants}.  Thus $q(K_*)=-k<0$.
If $j<0$, then $q(T)<0$ and $j=2q(T)$ is even.  Here $k=0$ would
split $(A,B)$ by the unramified norm criterion.  Hence again $k>0$
and $q(K_*)=-k<0$.

Since $q\notin S_0$, both $x$ and $\ell$ are integral at $q$.  Hence
\[
 \ell^2+K_*=K_*\left(1+\frac{\ell^2}{K_*}\right)
\]
has the same local norm coset as $K_*$, since the second factor is
a principal unit and therefore a square.  By
\eqref{eq:nf4-norm-identities}, this is the coset of $B$, which is
not a norm at the ramified place $q$.  This contradicts
\eqref{eq:nf4-core}.
\end{proof}

\subsection{Local points and a rational point}

\begin{lemma}\label{lem:nf4-completeness}
Suppose that $x\in K$ is integral at $v_0$ and has a pole at some
$w\notin S_1$.  Then equation \eqref{eq:nf4-core} has a solution in
$K^4$.
\end{lemma}

\begin{proof}
Choose $t$ by Lemma~\ref{lem:nf4-target} and fix the resulting $a,A,E$.
Now regard
\[
 V(T)=T^2-T-c^2a^2\ \ \t{and}\ \ F(T)=MV(T)-\pi h
\]
as polynomials in $T$.  Since $x$ is integral at $v_0$, $\ell$ and
$M$ are units there.  The discriminant square classes of $V$ and $F$
are represented by
\[
 D=1+4c^2a^2\ \ \t{and}\ \ D+4\pi h/M.
\]
Both are nonsquare units at $v_0$: the first by our parameter choice,
and the second because $v_0(\pi h)=2$.  Thus $V$ and $F$ are
irreducible separable quadratics over $K$.  They have no common root,
since $F=-\pi h\ne0$ at a root of $V$.

Let $\mathcal X$ be a smooth projective Ch\^atelet model of
\eqref{eq:nf4-surface}.  By Lemma~\ref{lem:chatelet-brauer}, we may put
\[
 \beta=(A,V(T))\in\operatorname{Br}\mathcal X,
 \qquad \delta=(A,\pi).
\]
We construct local affine points $P_v$ satisfying
\begin{equation}\label{eq:nf4-invariants}
 \begin{gathered}
 \operatorname{inv}_v\beta(P_v)=\operatorname{inv}_v\delta
       \quad(v\ne v_0,w),\\
 \operatorname{inv}_{v_0}\beta(P_{v_0})=0\ \ \t{and}\ \ 
  \operatorname{inv}_w\beta(P_w)=\tfrac12.
 \end{gathered}
\end{equation}

At a split place, choose $T$ away from the finitely many zeros of
$VF$ and use surjectivity of the split norm.  Both classes vanish
there.  This handles every place of $C$ and every archimedean place.

Let $v\notin C\cup\{v_0,w\}$ be a place where $E_v/K_v$ is
unramified quadratic.  Here $\pi,c,h$ are units, $v(a)=0$, and
$k=v(A)\ge0$ is even.  Since $v(A\ell^2)$ is even, any negative
value of $v(M)$ is even.  If $v(M)$ is even, choose $T$ of
sufficiently negative valuation that
\[
 v(V(T))=2v(T)\ \ \t{and}\ \ v(F(T))=v(M)+2v(T)<0.
\]
Both factors are norms.  If $v(M)$ is odd, it is positive; choose
integral $T$ with $V(T)$ a unit.  Such a residue class exists because
a quadratic polynomial has at most two roots.  Then
$F(T)\equiv-\pi h\pmod{\m_v}$ is a unit, so again both factors are
norms.  In both cases, $\beta(P_v)=0=\delta_v$.

Next let $v\notin C\cup\{v_0,w\}$ be a place where $E_v/K_v$ is
ramified.  Then $v(a)=0$ and $k=v(A)>0$ is odd.  Since
$1+4a^2\equiv0\pmod{\m_v}$, $-1$ is a square in $\kappa_v$.
Write $q=|\kappa_v|>5$, and put
\[
 R=T-\tfrac12\ \ \t{and}\ \  V(T)=R^2+h-c^2A/4.
\]
The odd valuation $v(A\ell^2)=k+2v(\ell)$ is nonzero.
If it is positive, $M\equiv\pi\pmod{\m_v}$.  Since $\pi h$ is a
nonzero square, there exist $R,W\in\kappa_v^\times$ with
\[
 W^2-\pi R^2=\pi h.
\]
Indeed, the conic has $q-\chi(\pi)$ affine points; excluding zero
coordinates leaves $q-3-2\chi(\pi)>0$ points, where $\chi$ is the
quadratic character of $\kappa_v$.  Lift $R$ and take $T=R+1/2$.
Then
\[
 V(T)\equiv W^2/\pi\ \ \t{and}\ \  F(T)\equiv\pi R^2\pmod{\m_v}.
\]
Both factors have the square class of $\pi$, so their product is a
square, and $\beta(P_v)=(A,\pi)=\delta_v$.

If $v(A\ell^2)<0$, take $T=1/2$.  Then
$V(T)=h-c^2A/4$ has the square class of $h$, hence of $\pi$.
Furthermore,
\[
 M=A\ell^2\left(1+\frac{\pi}{A\ell^2}\right)
\]
is a norm by \eqref{eq:nf4-norm-identities}.  The identity
\[
 F(T)=MV(T)\left(1-\frac{\pi h}{MV(T)}\right)
\]
shows that $F(T)$ and $V(T)$ have the same norm coset, since the last
factor is a principal unit square.  Their product is a norm, and
again $\beta(P_v)=\delta_v$.

At $v_0$, choose $T$ integral.  Then $V(T)$ and $M$ are units and
$v_0(\pi h)=2$, so $F(T)$ is also a unit.  The extension is
unramified quadratic, and hence these units are norms.  Thus
\[
 \operatorname{inv}_{v_0}\beta(P_{v_0})=0\ \ \t{and}\ \ 
 \operatorname{inv}_{v_0}\delta=\tfrac12.
\]
At the target place $w$, put $w(x)=-m<0$ and choose $T=T_w$ from
Lemma~\ref{lem:nf4-target}.  Then
\[
 w(\ell)=-m,\quad w(M)=-2m,\quad w(V(T))=1,
 \quad w(F(T))=1-2m.
\]
The product $V(T)F(T)$ has even valuation and is a norm from the
unramified quadratic extension $E_w/K_w$, whereas $V(T)$ is not.
Consequently,
\[
 \operatorname{inv}_w\beta(P_w)=\tfrac12
 \ \ \t{and}\ \ \operatorname{inv}_w\delta=0.
\]
This proves \eqref{eq:nf4-invariants}.

The local points form an adelic point of the projective surface
$\mathcal X$.  Hilbert reciprocity for $\delta$ gives
\[
 \sum_v\operatorname{inv}_v\beta(P_v)
 =\sum_v\operatorname{inv}_v\delta-\tfrac12+\tfrac12=0.
\]
Lemma~\ref{lem:chatelet-global-point} now gives a $K$-point in the
affine surface \eqref{eq:nf4-surface}.  The invertible norm
transformation preceding that equation then gives \eqref{eq:nf4-core}.
\end{proof}

\subsection{The finitely many exceptional places}

\begin{proof}[Proof of Theorem~\ref{thm:main} when $\ch(K)\ne2$]
Clear denominators in \eqref{eq:nf4-core}. As $d(t)$
never vanishes on $K$, this gives a polynomial
$P_0(x,t,T,y,z)\in K[x,t,T,y,z]$ with exactly the same solutions.
More explicitly, writing
\[
 A_0=d(t)^2+4n(t)^2\ \ \t{and}\ \ U=d(t)^2(T^2-T)-c^2n(t)^2,
\]
we may take
\[
 P_0=U\bigl(d(t)^2y^2-A_0z^2+A_0(1+\pi x)^2
                      +\pi d(t)^2\bigr)-\pi h d(t)^4.
\]

For each $v\in S_1\sm S_0$, choose $\varpi_v\in K$ with
$v(\varpi_v)=1$.  By \cite[Propositions~4.2 and 2.2]{Daans2024}, there is a
polynomial $J_v\in K[X,Z_1,Z_2,Z_3]$ such that, for each $a\in K$ we have
\[
 a\in\cO_v\iff\exists z_1,z_2,z_3\in K\,
 [J_v(a,z_1,z_2,z_3)=0].
\]
The element $\pi$ is not a square in $K$, by
\eqref{eq:nf4-prime}.  Therefore the polynomial
\[
 P_v(x,w,z_1,z_2,z_3)
 =(xw-1)^2-\pi J_v(w/\varpi_v,z_1,z_2,z_3)^2
\]
has a zero in its four witness variables if and only if $v(x)<0$.
Indeed, its vanishing forces $w=x^{-1}$ and
$w/\varpi_v\in\cO_v$, and these conditions are equivalent to
$v(x)<0$.

Identify the four witness variables of every $P_v$ and $P_0$ with
one tuple $\boldsymbol y\in K^4$, and put
\[
 G_{K,S_0}(x,\boldsymbol y)
 =P_0(x,\boldsymbol y)
       \prod_{v\in S_1\sm S_0}P_v(x,\boldsymbol y).
\]
Lemma~\ref{lem:nf4-soundness} and the preceding equivalence show that
no factor has a zero when $x\in\cO_{S_0}$.  Conversely, suppose that
$x\notin\cO_{S_0}$.  If $x$ has a pole at a place of $S_1\sm S_0$,
the corresponding $P_v$ has a zero.  Otherwise $x$ is integral at
$v_0$, since $v_0\in S_1\sm S_0$, and $x$ has a pole outside $S_1$.
Lemma~\ref{lem:nf4-completeness} then gives a zero of $P_0$.
Thus
\[
 x\notin\cO_{S_0}\iff\exists\boldsymbol y\in K^4\,
 [G_{K,S_0}(x,\boldsymbol y)=0],
\]
whose negation is the asserted universal definition.
\end{proof}

\section{Four unknowns in characteristic 2}\label{sec:char2-four}
\setcounter{equation}{0}

Throughout this section, $K$ is a global function field of characteristic
$2$. All constants and local data are chosen afresh for this case.

\subsection{Quaternion algebras and differentials}

For a field $F$ of characteristic $2$, set
\[
 \wp(F)=\{y^2+y:y\in F\}\ \ \t{and}\ \ 
 \operatorname{AS}_F(A)=F[U]/(U^2+U+A).
\]
The latter is a quadratic field when $A\notin\wp(F)$ and is
$F\times F$ otherwise. We write $[A,B)$ for the quaternion algebra with
generators
\[
 i^2+i=A,\qquad j^2=B,\qquad ij+ji=j.
\]
Addition of quaternion algebras below means addition of their Brauer
classes. We use the standard cyclic presentation, quadratic embedding
criterion, and local invariant formula; see
\cite[Proposition~2.5.3 and Corollary~2.5.5]{GilleSzamuely}
and \cite[Theorem~3.5 and Proposition~3.6]{Daans2024}.
For a quaternion algebra $Q/K$, let
\[
 \Delta(Q)=\{v\in V_K:\ Q\otimes_KK_v\text{ is division}\}.
\]
This set is finite and has even cardinality. Conversely, every finite
set of even cardinality is the ramification set of a quaternion algebra.
These assertions follow from the global Brauer exact sequence and the
equality of period and index over global fields
\cite[Corollary~6.5.4 and Remark~6.5.5]{GilleSzamuely}.

If $\omega$ is a rational differential, $v(\omega)$ denotes its
valuation as a differential. Thus, for a local uniformizer $\varpi$,
$v(f\,d\varpi)=v(f)$. In particular,
\[
 v(df)\geq v(f)-1
\]
when $df\ne0$, with the usual interpretation $v(0)=+\infty$.
Over $K_v$ we use continuous differentials; the same convention and
inequality apply.
We use the separating-element criterion, Riemann--Roch, and the
Artin--Schreier genus formula in their standard function-field forms;
see \cite{Stichtenoth}.

\subsection{A one-parameter quaternion family}

\begin{lemma}\label{lem:c2-fixed-slot}
If $\pi\in K\sm K^2$, then
$K=K^2\oplus\pi K^2$ and
$K_v=K_v^2\oplus\pi K_v^2$ for every $v\in V_K$.
Over any of these fields, every quaternion algebra has a presentation
$[A,\pi)$, and
\begin{equation}\label{eq:c2-splitting}
 [A,\pi)\text{ is split}
 \iff
 A=r^2+r+\pi s^2
 \quad\text{for some }r,s.
\end{equation}
\end{lemma}

\begin{proof}
Let $k$ be the full constant field of $K$. Since $k$ is perfect and
$\pi\notin K^2$, the element $\pi$ is separating: $K/k(\pi)$ is finite
separable. Also $[K:K^2]=2$, which gives the first decomposition.

We check that $\pi$ remains nonsquare in every completion. Let $w$ be
the place of $k(\pi)$ below $v$. The extension
$K_v/k(\pi)_w$ is finite separable. At the infinite place of $k(\pi)$,
the valuation of $\pi$ is $-1$, so $\pi$ is nonsquare. At a finite
place corresponding to an irreducible $f\in k[T]$, one has
$w(f(\pi))=1$. If $\pi$ were a square in $k(\pi)_w$, then $f(\pi)$
would also be a square, since every coefficient of $f$ has a square
root in $k$. This is impossible. A separable algebraic extension
contains no new purely inseparable algebraic elements, so $\pi$ is
nonsquare in $K_v$. Since $[K_v:K_v^2]=2$, the second decomposition
follows.

For the fixed-slot assertion, work over a field $F$ with
$F=F^2\oplus\pi F^2$. Suppose first that $[A,B)$ is division, and write
$B=P^2+\pi Q^2$. Then $Q\ne0$, since a square second slot gives a split
algebra. For generators $i,j$ as above, put
\[
 j'=\frac{j+P}{Q}\ \ \t{and}\ \ 
 i'=i+\frac{P}{B}ij.
\]
Direct multiplication gives
\[
 j'^2=\pi,\qquad i'j'+j'i'=j',\qquad
 i'^2+i'=\frac{A\pi Q^2}{B}.
\]
The change of generators is invertible, so this gives a presentation
with second slot $\pi$. The split algebra is $[0,\pi)$.

Finally, if $A\in\wp(F)$, then \eqref{eq:c2-splitting} holds with $s=0$.
Otherwise, $[A,\pi)$ is split precisely when $\pi$ is a norm from
$\operatorname{AS}_F(A)$. Writing that norm as
\[
 \pi=x^2+xy+Ay^2
\]
gives $y\ne0$, since $\pi$ is nonsquare, and hence
$A=(x/y)^2+x/y+\pi/y^2$. Conversely, such an expression with
$s\ne0$ gives the displayed norm identity with $y=s^{-1}$ and
$x=r/s$. This proves \eqref{eq:c2-splitting}.
\end{proof}

\begin{lemma}\label{lem:c2-identity}
Let $F=F^2\oplus\pi F^2$, let $\eta\in F^\times$, and let $t\in F$.
Then
\begin{equation}\label{eq:c2-identity}
 \left[\frac{\eta t}{t^2+\pi},\pi\right)
 \simeq
 \left[\frac{\eta^2}{\pi},t^2+\pi\right).
\end{equation}
If $E=\operatorname{AS}_F(\eta^2/\pi)$ is a field, the Brauer classes
on the left, as $t$ varies, are exactly
$\ker(\operatorname{Br}(F)[2]\to\operatorname{Br}(E)[2])$.
\end{lemma}

\begin{proof}
The denominator $t^2+\pi$ is nonzero. In the algebra on the left of
\eqref{eq:c2-identity}, set
\[
 j'=j+t\ \ \t{and}\ \ 
 i'=i+\frac{t}{\pi}ij+\frac{\eta}{\pi}j.
\]
The defining relations give
\[
 j'^2=t^2+\pi,\qquad
 i'^2+i'=\frac{\eta^2}{\pi},\qquad
 i'j'+j'i'=j'.
\]
The change is invertible because
$(1+(t/\pi)j)^2=(t^2+\pi)/\pi\ne0$. This proves the identity.

Every class killed by the cyclic quadratic extension $E/F$ has index
dividing $2$. Its division representative therefore has degree $1$ or
$2$; in the latter case, the quadratic embedding criterion embeds $E$
in that representative. The cyclic presentation then writes the class
as $[\eta^2/\pi,B)$
\cite[Proposition~2.5.3 and Corollary~2.5.5]{GilleSzamuely}.
Write $B=P^2+\pi Q^2$. For a nonzero class, $Q\ne0$; then $t=P/Q$
gives
\[
 [\eta^2/\pi,B)
 =
 [\eta^2/\pi,t^2+\pi).
\]
The zero class is obtained by $t=0$. Conversely, every algebra on the
right of \eqref{eq:c2-identity} is split by $E$.
\end{proof}

\begin{lemma}\label{lem:c2-realization}
Fix $\pi\in K\sm K^2$, $u\in K$, and $\eta\in K^\times$, and put
\[
 a(t)=u+\frac{\eta t}{t^2+\pi}.
\]
Suppose that $E=\operatorname{AS}_K(\eta^2/\pi)$ is a field and splits
$Q_0+[u,\pi)$, where $Q_0$ is a quaternion algebra over $K$.
Then $[a(t),\pi)\simeq Q_0$ for some $t\in K$.
The global choices of $t$ with this property approximate any finite
collection of local choices with the corresponding local property.
\end{lemma}

\begin{proof}
The existence assertion follows from Lemma~\ref{lem:c2-identity}.
To prove the approximation assertion, write $Q_0=[A_0,\pi)$ using
Lemma~\ref{lem:c2-fixed-slot}, and put $D_0=A_0+u$.
By \eqref{eq:c2-splitting}, equality of the two quaternion classes is
equivalent to
\[
 r^2+r+\pi s^2
 =
 D_0+\frac{\eta t}{t^2+\pi}.
\]
Under the substitution $R=rt+\pi s$, $S=r+st$, this is the affine
chart $W=1$ of
\begin{equation}\label{eq:c2-quadric}
 R^2+\pi S^2+tR+\pi SW+D_0t^2+\eta tW+D_0\pi W^2=0.
\end{equation}
The polar matrix, in the order $R,S,t,W$, is
\[
 \begin{pmatrix}
 0&0&1&0\\
 0&0&0&\pi\\
 1&0&0&\eta\\
 0&\pi&\eta&0
 \end{pmatrix},
\]
whose determinant is $\pi^2\ne0$. Thus \eqref{eq:c2-quadric} is a smooth
quadric. The already proved existence gives it a $K$-point with $W=1$.
Projection from a rational point makes a smooth quadric surface
birational to $\mathbb P^2$. The parametrizing open subset is dense
in the points over every completion, since the quadric is smooth.
Weak approximation on affine space therefore gives weak approximation
on this quadric.

Every prescribed local value of $t$ with the required quaternion class
lifts to an affine local point by \eqref{eq:c2-splitting}. On $W=1$, the
inverse substitution is
\[
 r=\frac{tR+\pi S}{t^2+\pi}\ \ \t{and}\ \ 
 s=\frac{R+tS}{t^2+\pi}.
\]
Approximating those local points on \eqref{eq:c2-quadric}, while retaining
$W\ne0$, proves the assertion. The auxiliary coordinates in this
argument are not variables in the final definition.
\end{proof}

\subsection{Two local calculations}

\begin{lemma}\label{lem:c2-finite-field}
Let $k=\mathbb F_q$ have characteristic $2$, with $q\geq64$.
For every $b\in k^\times$ and $c\in k$, there is $\lambda\in k^\times$
such that
\[
 \lambda^6+c\ne0\ \ \t{and}\ \ 
 \Tr_{k/\mathbb F_2}
 \left(\frac{b^2}{\lambda^6+c}\right)=1.
\]
\end{lemma}

\begin{proof}
Let $c_0$ be the unique square root of $c$ in $k$, and put
$f(T)=b/(T^3+c_0)$. If $c\ne0$, then $f$ has three simple geometric
poles. The smooth projective Artin--Schreier curve with function field
\[
 k(T,Y),\qquad Y^2+Y=f(T),
\]
is geometrically connected with genus $2$. If $c=0$, there is one
pole of order $3$, and the genus is $1$. These genus assertions follow
from the Artin--Schreier genus formula \cite{Stichtenoth}; the odd pole
orders also show that $f$ is not Artin--Schreier over $\overline{k}(T)$.

Let $r\leq3$ be the number of rational finite poles, and set
\[
 S=\sum_{\substack{t\in k\\t\text{ not a pole}}}
 (-1)^{\Tr_{k/\mathbb F_2}(f(t))}.
\]
Each rational pole has one rational point above it. At infinity,
$f=0$, so there are two rational points. Thus, for the smooth
projective curve $\mathcal C$, we have
\[
 \#\mathcal C(k)=q+S+2\ \ \t{and}\ \ |S+1|\leq4\sqrt q,
\]
where the second inequality is the Hasse--Weil bound
\cite{Stichtenoth}. After omitting $t=0$, the number of nonzero
nonpoles with trace one is at least
\[
 \frac{q-r-4\sqrt q-1}{2}
 \geq
 \frac{q-4\sqrt q-4}{2}>0.
\]
Choose such a $\lambda$. Since $\Tr(z^2)=\Tr(z)$, it has the required
property.
\end{proof}

\begin{lemma}\label{lem:c2-local-leading}
Let $v\in V_K$ satisfy $v(\pi)=v(d\pi)=0$. Suppose
$v(x)=-m<0$, $v(\eta)=-4m$, and $v(u)\geq0$.
For every $\lambda\in \kappa_v^\times$, there is $t_v\in K_v$ such that
\[
 a_v=u+\frac{\eta t_v}{t_v^2+\pi},\qquad
 a_v/x^2\equiv\lambda\pmod{\m_v},
 \qquad [a_v,\pi)\text{ is division}.
\]
\end{lemma}

\begin{proof}
Use the coefficient field $\kappa_v\subset K_v$ to lift
$\sqrt{\overline{\pi}}$ to an element $c_0\in K_v$.
The condition $v(d\pi)=0$ shows that
$\omega=\pi+c_0^2$ is a uniformizer.
Choose a unit $\beta\in K_v$ with
$\Tr_{\kappa_v/\mathbb F_2}(\overline{\beta})=1$, and set
$\epsilon=\pi\beta/\omega$. The fixed-slot change in the proof of
Lemma~\ref{lem:c2-fixed-slot}, applied to
$\pi=c_0^2+\omega$, gives
\[
 [\epsilon,\pi)\simeq
 [\epsilon\omega/\pi,\omega)=[\beta,\omega).
\]
This is division: $\operatorname{AS}_{K_v}(\beta)$ is unramified
quadratic, and a uniformizer is not a norm from an unramified
quadratic extension. Also $v(\epsilon)=-1$.

For a unit lift $\widetilde{\lambda}$, exactly one of
\[
 \widetilde{\lambda}x^2\ \ \t{and}\ \ 
 \widetilde{\lambda}x^2+\epsilon
\]
has division quaternion class with second slot $\pi$.
Call that element $a_v$. Both choices have valuation $-2m$ and the
required leading coefficient.

Put $c=(a_v-u)/\eta$. Then $v(c)=2m>0$, so
\[
 ct^2+t+c\pi=0
\]
has a root in $\m_v$ by Hensel's lemma: its value at $0$ is in $\m_v$
and its derivative is $1$. This root satisfies
$a_v=u+\eta t/(t^2+\pi)$.
\end{proof}

\subsection{Fixed constants and the core polynomial}

Choose distinct places $v_0,v_1\notin S_0$, and choose $\pi\in K$ by
weak approximation so that
\[
 v_0(\pi)=1\ \ \t{and}\ \  v_1(\pi)=-1.
\]
Then $\pi$ is nonsquare. Let $\delta$ be the quaternion algebra ramified
exactly at $v_0,v_1$, and write $\delta=[u,\pi)$ using
Lemma~\ref{lem:c2-fixed-slot}. We may arrange
\begin{equation}\label{eq:c2-u-normalization}
 v_0(u)=0\ \ \t{and}\ \
 \Tr_{\kappa_{v_0}/\mathbb F_2}(\overline{u})=1.
\end{equation}
Indeed, for any local unit $c$ with trace-one residue, $[c,\pi)$ is
the division quaternion over $K_{v_0}$. Hence
$u+c=r_0^2+r_0+\pi s_0^2$ locally by \eqref{eq:c2-splitting}.
Approximate $r_0,s_0$ by global elements and replace $u$ by
$u+r^2+r+\pi s^2$. This preserves $\delta$ and gives
\eqref{eq:c2-u-normalization}.

Choose nonzero $\eta_0,\sigma\in K$ satisfying
\[
 v_0(\eta_0)\geq1,\quad v_1(\eta_0)=-1\ \ \t{and}\ \ 
 v_0(\sigma)\geq0,\quad v_1(\sigma)=1.
\]
In particular $\sigma$ is nonsquare. For $x,t\in K$, put
\[
 \eta(x)=\eta_0(1+\sigma x^4)\ \ \t{and}\ \ 
 a(t,x)=u+\frac{\eta(x)t}{t^2+\pi}.
\]
Neither $\eta(x)$ nor $t^2+\pi$ vanishes.
If $x\in\cO_{v_0}$, then $\eta(x)\in\m_{v_0}$ and
$t/(t^2+\pi)\in\cO_{v_0}$ for every $t$. For the last assertion,
$v_0(t)\leq0$ gives valuation $-v_0(t)$ for this quotient, whereas
$v_0(t)\geq1$ gives valuation $v_0(t)-1$. Consequently,
\begin{equation}\label{eq:c2-anchor}
 x\in\cO_{v_0}\ \Longrightarrow\
 a(t,x)\equiv u\pmod{\m_{v_0}},\quad
 v_0\in\Delta([a(t,x)^2,\pi)).
\end{equation}
If $x\in\cO_{v_1}$, then
\begin{equation}\label{eq:c2-v1}
 v_1(\eta(x))=-1\ \ \t{and}\ \ 
 v_1(\eta(x)^2/\pi)=-1.
\end{equation}
Thus $\eta(x)^2/\pi\notin\wp(K_{v_1})$.

Fix a finite set $C\subset V_K\sm\{v_0\}$ containing $S_0$, $v_1$,
all zeros and poles of $\pi,u,\eta_0,\sigma$ other than $v_0$, the
support of the divisor of $d\pi$ other than $v_0$, and all places
with residue field cardinality less than $64$ other than $v_0$.
Choose $\kappa\in K$ with no poles outside $C$, such that
\begin{equation}\label{eq:c2-kappa}
 v_0(\kappa)>0,\ \ 
 v(\kappa)<\min\{0,6v(u)\}\ \ \t{and}\ \ 
 2\nmid v(\kappa)\ \ (v\in C).
\end{equation}

Here is a precise Riemann--Roch construction of $\kappa$. For each
$v\in C$, take a sufficiently large odd positive integer $n_v$ with
$-n_v<\min\{0,6v(u)\}$. Let
$\mathfrak D=\sum_{v\in C}n_vv$, and increase these integers until
\[
 \deg\bigg(\mathfrak D-v_0-\sum_{v\in C}v\bigg)>2g_K-2.
\]
Here $g_K$ is the genus of $K$; for a divisor $D'$, write
$\mathcal L(D')=\{0\}\cup\{f\in K^\times:
\operatorname{div}(f)+D'\geq0\}$.
Riemann--Roch makes the leading-coefficient map
\[
 \mathcal L(\mathfrak D-v_0)\longrightarrow
 \bigoplus_{v\in C}
 \m_v^{-n_v}/\m_v^{-n_v+1}
\]
surjective: its kernel is
$\mathcal L(\mathfrak D-v_0-\sum_{v\in C}v)$, and the dimension
difference is $\sum_{v\in C}\deg v$.
Specify a nonzero coefficient in every factor. The resulting element
has exactly the required pole at each $v\in C$, has positive valuation
at $v_0$, and is integral elsewhere. Since $C$ contains $v_1$, the
element $\kappa$ is nonsquare.

Put
\[
 \mathcal E=(C\cup\{v_0\})\sm S_0.
\]
This fixed finite set will be treated by local factors at the end.
For the main construction, write $a=a(t,x)$ and define, when the
displayed denominators are nonzero,
\[
 H=x^6+x^3+a^2,\qquad
 h=\frac{a^3}{H},\qquad
 \ell=\frac{u^6}{h^2+\kappa}.
\]
Our core equation is
\begin{equation}\label{eq:c2-embedding}
 r^2+r+a^2+\pi(s^2+sz+a^2z^2)=\ell.
\end{equation}
It has precisely the four witnesses $t,r,s,z$.

To explain \eqref{eq:c2-embedding}, let
$Q=[a^2,\pi)$ have generators $e,j$ with
$e^2+e=a^2$, $j^2=\pi$, and $ej+je=j$.
The element
\[
 \beta=r+e+(s+ze)j
\]
has reduced trace $1$ and reduced norm equal to the left side of
\eqref{eq:c2-embedding}. Thus a solution gives an element with
characteristic polynomial $Y^2+Y+\ell$.
In particular, at any completion where $\ell$ is Artin--Schreier,
a solution forces $Q$ to split: a division quaternion cannot contain
a trace-one element with split characteristic polynomial.
Conversely, if the quadratic field
$\operatorname{AS}_K(\ell)$ splits $Q$, the quadratic embedding
criterion supplies such an element, and its coordinates solve
\eqref{eq:c2-embedding}.

For an explicit polynomial, use the indeterminates $X,T,R,S,Z$, and set
\[
 \begin{gathered}
 D=T^2+\pi,\ \ 
 N=uD+\eta_0(1+\sigma X^4)T,\\
 F=D^2(X^6+X^3)+N^2,\ \ 
 G=N^6+\kappa D^2F^2.
 \end{gathered}
\]
Define
\[
 \begin{aligned}
 P_0={}&G\bigl[D^2(R^2+R+\pi(S^2+SZ))
                 +N^2(1+\pi Z^2)\bigr]+u^6D^4F^2.
 \end{aligned}
\]
On the locus $DFG\ne0$, the substitutions
\[
 a=N/D,\qquad H=F/D^2,\qquad
 h=N^3/(DF),\qquad \ell=u^6D^2F^2/G
\]
show that $P_0=0$ is equivalent to \eqref{eq:c2-embedding}.
The total degree of $P_0$ is $42$:
$D,N,F,G$ have degrees at most $2,5,10,30$, respectively, and the
degree-$42$ term comes from $\pi N^8Z^2$.
No degree-$42$ bound is asserted for the final polynomial after the
fixed local factors are included.

\subsection{Soundness and completeness}

\begin{proof}[Proof of Theorem~\ref{thm:main} in the case $\mathrm{ch}(K)=2$]
We first prove that
\begin{equation}\label{eq:c2-core-soundness}
 x\in\cO_{S_0}
 \ \Longrightarrow\
 P_0(x,t,r,s,z)\ne0
 \quad(t,r,s,z\in K).
\end{equation}
Suppose that $x\in\cO_{S_0}$ and $P_0(x,t,r,s,z)=0$.
Then $x\in\cO_{v_0}$, so \eqref{eq:c2-anchor} makes
$Q=[a(t,x)^2,\pi)$ division at $v_0$.
The polynomial $Y^2+Y+a^2$ is irreducible over $K_{v_0}$, and hence
over $K$. Therefore,
\[
 H=x^6+x^3+a^2
   =\N_{K(e)/K}(x^3+e)\ne0\ \ \t{and}\ \  e^2+e=a^2.
\]
Also $D\ne0$ because $\pi$ is nonsquare, and $h^2+\kappa\ne0$
because $\kappa$ is nonsquare. Thus $F,G\ne0$, and the polynomial
equation is an actual solution of \eqref{eq:c2-embedding}.

For $v\in C$, the odd valuation in \eqref{eq:c2-kappa} prevents
cancellation:
\[
 v(h^2+\kappa)
 =\min\{2v(h),v(\kappa)\}
 \leq v(\kappa)<6v(u).
\]
It follows that $v(\ell)>0$, so $\ell\in\wp(K_v)$ by Hensel's lemma.
Equation \eqref{eq:c2-embedding} forces $Q$ to split at every $v\in C$.

Now take $v\notin C\cup\{v_0\}$ and suppose that $Q$ is division
there. The elements $\pi,u$ are units. If $a$ were integral, the
quadratic algebra $\operatorname{AS}_{K_v}(a^2)$ would be unramified
or split; in either case the unit $\pi$ would be a norm. Thus
$v(a)<0$. Since $v(x)\geq0$, one obtains
\[
 v(H)=2v(a)\ \ \t{and}\ \  v(h)=v(a)<0.
\]
The element $\kappa$ is integral at $v$, so
\[
 v(h^2+\kappa)=2v(a)\ \ \t{and}\ \  v(\ell)=-2v(a)>0.
\]
Again $\ell\in\wp(K_v)$, and \eqref{eq:c2-embedding} contradicts division.
Consequently $\Delta(Q)=\{v_0\}$, contradicting the even cardinality
of a quaternion ramification set. This proves \eqref{eq:c2-core-soundness}.

We next prove core completeness for inputs with no pole in
$\mathcal E$. Suppose that $x$ is integral at every place in
$\mathcal E$ and has a pole at
$w\notin C\cup\{v_0\}$. Write $w(x)=-m$, where $m\geq1$, and put
$\eta=\eta(x)$. At $w$ the elements $\pi,u,\eta_0,\sigma$ and the
differential $d\pi$ are units. Hence
\[
 w(\eta)=-4m,\qquad
 w(\eta^2/\pi)=-8m,\qquad
 w\bigl(d(\eta^2/\pi)\bigr)=-8m.
\]
The last equality uses
$d(\eta^2/\pi)=\eta^2d\pi/\pi^2$.
If $\eta^2/\pi=q^2+q$, then $w(q)=-4m$, whereas
\[
 w(dq)\geq-4m-1>-8m,
\]
a contradiction. Thus $\eta^2/\pi\notin\wp(K_w)$.
At $v_1$, the same element is not Artin--Schreier by
\eqref{eq:c2-v1}, since $v_1\in\mathcal E$.
It follows that
$E_\eta=\operatorname{AS}_K(\eta^2/\pi)$ is a quadratic field,
nonsplit at both $v_1$ and $w$.

Let $Q_0$ be the quaternion algebra ramified exactly at $v_0,w$.
The class $Q_0+\delta$ is ramified exactly at $v_1,w$.
The local extension degree of $E_\eta/K$ at those two places is $2$,
so the local invariant formula and the global Brauer exact sequence
show that $E_\eta$ splits $Q_0+\delta$.
Lemma~\ref{lem:c2-realization} therefore gives global parameters satisfying
\begin{equation}\label{eq:c2-target-quaternion}
 [a(t,x),\pi)\simeq[a(t,x)^2,\pi)\simeq Q_0.
\end{equation}
The middle isomorphism follows from $a^2+a\in\wp(K)$.

We use the approximation assertion of that lemma to choose the
leading coefficient of $a$ at $w$. Since $\#\kappa_w\geq64$,
Lemma~\ref{lem:c2-finite-field}, with
$b=\overline{u}^{\,3}$ and $c=\overline{\kappa}$, gives
$\lambda\in \kappa_w^\times$ such that
\begin{equation}\label{eq:c2-target-trace}
 \lambda^6+\overline{\kappa}\ne0\ \ \t{and}\ \ 
 \Tr_{\kappa_w/\mathbb F_2}
 \left(\frac{\overline{u}^{\,6}}
 {\lambda^6+\overline{\kappa}}\right)=1.
\end{equation}
By Lemma~\ref{lem:c2-local-leading}, there is a local parameter $t_w$
with
\[
 a(t_w,x)/x^2\equiv\lambda\pmod{\m_w}\ \ \t{and}\ \ 
 [a(t_w,x),\pi)\text{ division}.
\]
This local quaternion has the same class as $Q_0\otimes_KK_w$.
Weak approximation in Lemma~\ref{lem:c2-realization} now gives a global
$t$ satisfying \eqref{eq:c2-target-quaternion} and preserving that leading
coefficient. For this choice,
\[
 w(a)=-2m,\qquad
 H/x^6\equiv1\pmod{\m_w},\qquad
 h\equiv\lambda^3\pmod{\m_w}.
\]
Equation \eqref{eq:c2-target-trace} says that
$\operatorname{AS}_{K_w}(\ell)$ is unramified quadratic.

At $v_0$, the input $x$ is integral, $a\equiv u$, and
$H=x^6+x^3+a^2$ is a unit by
\eqref{eq:c2-u-normalization}. Since $\kappa\in\m_{v_0}$, we have
\[
 \begin{aligned}
 \Tr_{\kappa_{v_0}/\mathbb F_2}(\overline{\ell})
 =\Tr_{\kappa_{v_0}/\mathbb F_2}
   \bigl((\overline{x}^{\,6}+\overline{x}^{\,3}
                          +\overline{u}^{\,2})^2\bigr)
 =\Tr_{\kappa_{v_0}/\mathbb F_2}(\overline{u}^{\,2})=1.
 \end{aligned}
\]
Thus $\operatorname{AS}_{K_{v_0}}(\ell)$ is also unramified quadratic.
The algebra $\operatorname{AS}_K(\ell)$ is therefore a quadratic
field, nonsplit at both ramification places of $Q_0$.
It splits $Q_0$ by the local invariant formula and global reciprocity.
The quadratic embedding criterion supplies an element of $Q_0$ with
trace $1$ and norm $\ell$. Expressing it in the basis
$1,e,j,ej$ gives $r,s,z\in K$ satisfying \eqref{eq:c2-embedding}.

All denominators used here are nonzero. Indeed,
\eqref{eq:c2-target-quaternion} and ramification at $v_0$ imply that
$K(e)$ is a field; hence $H=\N_{K(e)/K}(x^3+e)\ne0$.
Also $D\ne0$ and $h^2+\kappa\ne0$ by nonsquareness of
$\pi,\kappa$. Therefore the constructed witnesses give
$P_0(x,t,r,s,z)=0$.

It remains to include the fixed exceptional places.
For each $v\in\mathcal E$, choose a uniformizer
$\varpi_v\in K$. By
\cite[Propositions~4.2 and 2.2]{Daans2024}, there is a polynomial
$J_v\in K[Y,R,S,Z]$ such that
\[
 y\in\cO_v
 \iff
 \exists r,s,z\in K\ [J_v(y,r,s,z)=0].
\]
Define
\[
 P_v(X,T,R,S,Z)
 =(XT-1)^2+\pi J_v(T/\varpi_v,R,S,Z)^2.
\]
This is a polynomial over $K$, since $\varpi_v$ is a fixed nonzero
constant. Nonsquareness of $\pi$ gives
\[
 \begin{aligned}
 \exists t,r,s,z\ [P_v(x,t,r,s,z)=0]
 &\iff
 \exists t\ [xt=1,\ t/\varpi_v\in\cO_v]\\
 &\iff v(x)<0.
 \end{aligned}
\]
Finally, set
\[
 P=P_0\prod_{v\in\mathcal E}P_v.
\]
All factors use the same four variables $T,R,S,Z$.
For $x\in\cO_{S_0}$, none of the factors has a zero over $K$, by
\eqref{eq:c2-core-soundness} and the local equivalence just proved.
If $x\notin\cO_{S_0}$, either it has a pole at a place in
$\mathcal E$, or it is integral throughout $\mathcal E$ and has a
pole outside $C\cup\{v_0\}$. The corresponding local factor vanishes
in the first case, and core completeness makes $P_0$ vanish in the
second. Negating this existential definition proves
Theorem~\ref{thm:main} in characteristic $2$.
\end{proof}

\section{Four unknowns over \texorpdfstring{$\Q$}{Q}}\label{sec:q-four}
\setcounter{equation}{0}

We prove Theorem~\ref{thm:q-four}.  In this section, $v_p$ is normalized
by $v_p(p)=1$, and $\Z_p$ is the valuation ring of $\Q_p$.  We write
$(A,B)$ for the Brauer class of a quaternion algebra.  If
$E=\Q(\eta)$ with $\eta^2=A\notin\Q^{\times2}$, put
\[
 \N_E(u+v\eta)=u^2-Av^2.
\]
At a place where $A$ is a square, the same formula is the norm of the
split quadratic algebra.  We use the standard local norm criteria and
Hilbert reciprocity; see \cite{GilleSzamuely,SerreLocalFields}.  In
particular, the norms from an unramified quadratic extension of a
nonarchimedean local field are exactly the nonzero elements of even
valuation.

\subsection{Parameters and norm identities}

For $s,t\in\Q$, use $d,A_0,U$ from Theorem~\ref{thm:q-four} and put
\begin{equation}\label{eq:q4-parameters}
 \begin{gathered}
 a=\frac {d+2t}d=1+\frac{2t}{1+2t^2},\qquad \rho=\frac sd,
 \qquad A=1+4a^2=\frac{A_0}{d^2},\\
 \widehat A=1+36a^2=9A-8,\qquad
 V=\rho^2-\rho-9a^2=\frac U{d^2},\qquad B=2V.
 \end{gathered}
\end{equation}

\begin{lemma}\label{lem:q4-automatic}
For every $s,t\in\Q$, the parameters in \eqref{eq:q4-parameters}
satisfy
\[
 a\in1+2\Z_2,\qquad A\equiv\widehat A\equiv5\pmod{8},
 \qquad V\ne0.
\]
The quaternion algebra $(A,B)$ is ramified at $2$ and at some odd prime,
and it is split at the real place.
\end{lemma}

\begin{proof}
We have $d>0$.  If $v_2(t)\ge0$, then $2t/d\in2\Z_2$.
If $v_2(t)=-m<0$, then
\[
 v_2(d)=1-2m\ \ \t{and}\ \  v_2(2t/d)=m\ge1.
\]
Thus $a\in1+2\Z_2$, and the two congruences follow.  The discriminant
of $T^2-T-9a^2$ is $\widehat A$, a nonsquare in $\Q_2$, so $V\ne0$.
Moreover,
\[
 v_2(B)=
 \begin{cases}
 1&\t{if}\ \rho\in\Z_2,\\
 1+2v_2(\rho)&\t{if}\ v_2(\rho)<0.
 \end{cases}
\]
Since $\Q_2(\sqrt A)/\Q_2$ is unramified quadratic, this odd valuation
gives ramification at $2$.  Since $A>0$, the real place is split.
Hilbert reciprocity now supplies an odd ramified prime.
\end{proof}

Set $E=\Q(\eta)$, where $\eta^2=A$.  Direct calculation gives
\begin{equation}\label{eq:q4-norm-identities}
 \begin{gathered}
 \N_E(2a+\eta)=-1,\qquad \N_E(A+2a\eta)=A,\\
 \N_E((2\rho-1)+3\eta)=4V-8=2(B-4).
 \end{gathered}
\end{equation}
In particular, $B\ne4$.  Define
\[
 K_*=\frac{2(B-4)}{AB}=\frac{2(V-2)}{AV}.
\]
All denominators are nonzero, and
\begin{equation}\label{eq:q4-same-norm-class}
 \frac{K_*}{B}=
 \N_E\left(\frac{(2\rho-1)+3\eta}{B(A+2a\eta)}\right).
\end{equation}
Thus $K_*$ and $B$ represent the same coset modulo the local norm group
at every place.

For a free input $x\in\Q$, put
\[
 \ell=2x+1,\qquad M=A\ell^2+2,
 \qquad R=\ell^2+K_*=\frac{MV-4}{AV}.
\]
The following assertions are equivalent:
\begin{align}
 &\exists u,v\in\Q\,[u^2-Av^2=R];
 \label{eq:q4-detector}\\
 &\exists u,v\in\Q\,[V(u^2-Av^2+M)=4];
 \label{eq:q4-compressed}\\
 &\exists Y,Z\in\Q\,[Y^2-AZ^2=V(MV-4)].
 \label{eq:q4-product-norm}
\end{align}
Indeed, multiplication in $E$ by $\eta$ multiplies the
norm by $-A$ and gives \eqref{eq:q4-compressed} from
\eqref{eq:q4-detector}.  Starting again from \eqref{eq:q4-detector},
multiplication by $V(A+2a\eta)$ multiplies the norm by $AV^2$ and gives
\eqref{eq:q4-product-norm}.  Both multipliers
are nonzero, so these changes of the two norm coordinates are invertible.
Finally, setting $\rho=s/d$, $u=y/d$ and $v=z$ in
\eqref{eq:q4-compressed}, and multiplying by $d^4$, gives precisely
$P(x,s,t,y,z)=0$.  Hence these transformations introduce neither an
additional unknown nor a solution caused by a vanishing denominator.

\begin{lemma}\label{lem:q4-soundness}
For $x\in\Z$, the equation $P(x,s,t,y,z)=0$ has no solution in $\Q^4$.
\end{lemma}

\begin{proof}
Suppose that such a solution exists.  Then $R=\ell^2+K_*$ is an $E$-norm
by \eqref{eq:q4-detector}.  By Lemma~\ref{lem:q4-automatic}, choose an
odd prime $q$ at which $(A,B)$ is ramified.  Necessarily $v_q(a)=0$:
if $v_q(a)>0$, then $A\in1+q\Z_q$ is a square; if $v_q(a)<0$, then
\[
 A=(2a)^2\bigl(1+(2a)^{-2}\bigr)
\]
is a square.  Either case would split $(A,B)$.

Write $k=v_q(A)\ge0$ and $j=v_q(B)$.  We claim that $v_q(K_*)<0$.
If $j>0$, then $B-4$ is a unit and $v_q(K_*)=-k-j<0$.
If $j=0$, ramification forces $k>0$, since a quaternion algebra given
by two units over $\Q_q$ is split.  Also $B-4$ is a unit, since
$B\in4+q\Z_q$ would make $B$ a square.  Thus $v_q(K_*)=-k<0$.
If $j<0$, the formula for $B$ and $v_q(a)=0$ give
\[
 v_q(\rho)<0\ \ \t{and}\ \ j=2v_q(\rho)\in2\Z.
\]
Here $k=0$ would again split $(A,B)$ by the unramified norm criterion.
Consequently, $k>0$ and $v_q(K_*)=-k<0$.

Since $\ell\in\Z_q$, we have
\[
 R=K_*\left(1+\frac{\ell^2}{K_*}\right)
 \ \ \t{and}\ \  1+\frac{\ell^2}{K_*}\in1+q\Z_q\subseteq\Q_q^{\times2}.
\]
By \eqref{eq:q4-same-norm-class}, $R$ and $B$ have the same local norm
coset.  Ramification of $(A,B)$ says that this is the nontrivial coset,
contrary to \eqref{eq:q4-detector}.
\end{proof}

\subsection{Choosing a parameter at an odd prime}

\begin{lemma}\label{lem:q4-target-prime}
For every odd prime $p$, there exist $t\in\Z$ and $\rho_p\in\Q_p$ such
that
\[
 A(t)\in\Z_p^\times\sm\Q_p^{\times2}\ \ \t{and}\ \ 
 v_p\bigl(\rho_p^2-\rho_p-9a(t)^2\bigr)=1.
\]
\end{lemma}

\begin{proof}
Write $d(T)=1+2T^2$, $n(T)=d(T)+2T$, and
\[
 \begin{split}
 F_0(T)&=d(T)^2+4n(T)^2
       =20T^4+32T^3+36T^2+16T+5,\\
 G_0(T)&=d(T)^2+36n(T)^2
       =148T^4+288T^3+292T^2+144T+37.
 \end{split}
\]
Their discriminants and resultant are
\[
 \operatorname{disc}(F_0)=2^{20}\cdot17,\qquad
 \operatorname{disc}(G_0)=2^{20}\cdot3^4\cdot433,
 \qquad \operatorname{Res}(F_0,G_0)=2^{32}.
\]
If $p>256$ and $p\ne433$, their reductions are coprime squarefree
quartics.  Let $\chi$ be the quadratic character of $\F_p$, with
$\chi(0)=0$.  The multiplicative character-sum bound
\cite[Theorem~5.41]{LidlNiederreiter} gives
\[
 \bigg|\sum_{t\in\F_p}\chi(F_0(t))\bigg|\le3\sqrt p,
 \qquad
 \bigg|\sum_{t\in\F_p}\chi(G_0(t))\bigg|\le3\sqrt p,
\]
and
\[
 \bigg|\sum_{t\in\F_p}\chi(F_0(t)G_0(t))\bigg|\le7\sqrt p.
\]
Therefore
\[
 \frac14\sum_{t\in\F_p}
       (1-\chi(F_0(t)))(1+\chi(G_0(t)))
       \ge\frac{p-13\sqrt p}{4}.
\]
At the at most eight zeros of $F_0G_0$, each summand on the left
contributes at most $1/2$.  Hence the number of $t\in\F_p$ with
$\chi(F_0(t))=-1$ and $\chi(G_0(t))=1$ is at least
\[
 \frac{p-13\sqrt p-16}{4}>0.
\]
For such $t$, neither $d(t)$ nor $n(t)$ vanishes: otherwise $F_0(t)$
would be a square.  Lifting $t$ to an integer yields
\begin{equation}\label{eq:q4-target-residues}
 a(t)\in\Z_p^\times,\qquad
 \left(\frac{A(t)}p\right)=-1,
 \qquad\left(\frac{\widehat A(t)}p\right)=1.
\end{equation}
Thus $T^2-T-9a(t)^2$ has a simple root over $\Q_p$.  A point at
distance of valuation one from this root has polynomial value of
valuation one.

For the odd primes $p\le256$, except $p=5$, and for $p=433$, the
following choices satisfy \eqref{eq:q4-target-residues}:
\begin{center}
\small
\begin{tabular}{c|p{0.80\textwidth}}
$t$&$p$\\ \hline
0&$3,7,47,53,67,73,83,107,127,137,157,173,197,223,233,433$\\
1&$13,17,19,23,37,79,179,181,251$\\
2&$43,97,101,109,113,139,163,211$\\
3&$29,61,103,199,227$\\
4&$89,149,151,191,241$\\
5&$11,239$\\
6&$41,167,193$\\
7&$131$\\
9&$59$\\
10&$229$\\
14&$71$\\
15&$31$
\end{tabular}
\end{center}
These finite checks amount to
\[
 \begin{gathered}
 d(t)n(t)\not\equiv0\pmod p,\\
 F_0(t)^{(p-1)/2}\equiv-1\pmod p,
 \qquad G_0(t)^{(p-1)/2}\equiv1\pmod p.
 \end{gathered}
\]
For $p=5$, take $t=2$.  Then
\[
 a=\frac{13}{9},\qquad A=\frac{757}{81}\equiv2\pmod5,
 \qquad\widehat A=\frac{685}{9}.
\]
Since
\[
 V(1/2)=-\widehat A/4=-\frac{685}{36}
\]
has valuation one, we may take $\rho_5=1/2$.
\end{proof}

\subsection{The Brauer group of the associated surface}

For $x\in\Q\cap\Z_2$ and $t\in\Q$, retain $a,A,\ell,M$ above and put
\[
 V(T)=T^2-T-9a^2\ \ \t{and}\ \  F(T)=MV(T)-4.
\]
Let $\mathcal X$ be a smooth projective Ch\^atelet model of
\begin{equation}\label{eq:q4-chatelet}
 Y^2-AZ^2=V(T)F(T).
\end{equation}
This is a separable quartic equation.  Indeed, $\ell$ is a $2$-adic
unit, so $M\equiv7\pmod8$, and the discriminant square classes of
$V$ and $F$ are represented by
\[
 \widehat A\ \ \t{and}\ \  \widehat A+16/M,
\]
both congruent to $5$ modulo $8$.  Thus the two factors are irreducible
and separable over $\Q$.  They have no common root, since $F=-4$ at a
root of $V$.  Also $M>0$.  The conic bundle model has precisely these
two degenerate closed fibres, and its fibre at infinity is smooth,
with equation $Y^2-AZ^2=MW^2$.

By Lemma~\ref{lem:chatelet-brauer}, the class
$ \beta=(A,V(T))$
extends to $\operatorname{Br}\mathcal X$ and generates
$\operatorname{Br}\mathcal X/\operatorname{Im}(\operatorname{Br}\Q)$.

\subsection{Local points and the global argument}

\begin{lemma}\label{lem:q4-completeness}
If $x\in\Q\cap\Z_2$ and $x\notin\Z$, then
$P(x,s,t,y,z)=0$ has a solution in $\Q^4$.
\end{lemma}

\begin{proof}
Choose an odd prime $p$ with $v_p(x)<0$ and choose $t\in\Z$ as in
Lemma~\ref{lem:q4-target-prime}.  Fix the resulting $a,A,E$ and
$\mathcal X$.  Put $\delta=(A,2)\in\operatorname{Br}\Q$.  We construct
local points $P_v$ on \eqref{eq:q4-chatelet} such that
\begin{equation}\label{eq:q4-local-invariants}
 \begin{gathered}
 \operatorname{inv}_q\beta(P_q)=\operatorname{inv}_q\delta
       \quad(q\ne2,p),\\
 \operatorname{inv}_2\beta(P_2)=0\ \ \t{and}\ \ 
 \operatorname{inv}_p\beta(P_p)=\tfrac12.
 \end{gathered}
\end{equation}
Here $\operatorname{inv}_v$ is the local Brauer invariant.

At a split place, the norm is surjective.  Choosing $T$ away from the
zeros of $VF$ gives a local point, and both $\beta(P_v)$ and
$\delta_v$ vanish.  This includes the real place, since $A>0$.

Suppose that $q\ne p$ is odd and $E_q/\Q_q$ is unramified quadratic.
The argument in Lemma~\ref{lem:q4-soundness} gives $v_q(a)=0$.
Thus $k=v_q(A)\ge0$ is even, and
\[
 v_q(A\ell^2)=k+2v_q(\ell)\in2\Z.
\]
It follows that $v_q(M)<0$ implies $v_q(M)$ is even; in particular,
an odd value of $v_q(M)$ must be positive.  If $v_q(M)$ is even,
choose $T$ of sufficiently negative valuation so that
\[
 v_q(V(T))=2v_q(T)\ \ \t{and}\ \ 
 v_q(F(T))=v_q(M)+2v_q(T)<0.
\]
Both values are even, so both factors are norms.  If $v_q(M)$ is odd
and positive, choose $T\in\Z_q$ with $V(T)\in\Z_q^\times$.
Such a residue class exists, since a quadratic polynomial has at most
two roots and $q\ge3$.  Then $F(T)\equiv-4\pmod q$, so both factors
are unit norms.  In either case we obtain a point with
$\beta(P_q)=0=\delta_q$.

Suppose next that $q$ is odd and $E_q/\Q_q$ is ramified.  Again
$v_q(a)=0$, and $k=v_q(A)>0$ is odd.  Since $1+4a^2\equiv0\pmod q$,
we have $q\equiv1\pmod4$ and $q\ge5$.  Write
\[
 r=T-\tfrac12\ \ \t{and}\ \ V(T)=r^2+2-9A/4.
\]
The valuation $v_q(A\ell^2)=k+2v_q(\ell)$ is odd, so it is nonzero.
If it is positive, then $M\equiv2\pmod q$.  There are nonzero
$r,w\in\F_q$ with $w^2-2r^2=4$: the conic has
$q-\chi_q(2)$ affine points, and removing the points with $r=0$ or
$w=0$ leaves
\[
 q-3-2\chi_q(2)>0.
\]
For $q=5$ this number is $4$; when $\chi_q(2)=1$, the condition
$q\equiv1\pmod4$ implies $q\ge17$.  Lift $r$ and take $T=r+1/2$.
Then
\[
 V(T)\equiv w^2/2\ \ \t{and}\ \  F(T)\equiv2r^2\pmod q.
\]
Both are units with the square class of $2$, so their product is a
square and $\beta(P_q)=(A,2)=\delta_q$.

If $v_q(A\ell^2)<0$, take $T=1/2$.  Then $V(T)=2-9A/4$ has the
square class of $2$, and
\[
 M=A\ell^2\left(1+\frac2{A\ell^2}\right)
\]
is a norm by \eqref{eq:q4-norm-identities}, since the parenthesized
factor is a square.  Since $v_q(M)<0$, the identity
\[
 F(T)=MV(T)\left(1-\frac4{MV(T)}\right)
\]
shows that $F(T)$ and $V(T)$ have the same norm coset.  Their product
is therefore a norm, and again $\beta(P_q)=\delta_q$.

At $2$, choose $T\in\Z_2$.  Then $V(T)$, $M$ and $F(T)$ are units,
hence norms from the unramified quadratic extension $E_2/\Q_2$.
Thus $\operatorname{inv}_2\beta(P_2)=0$, whereas
$\operatorname{inv}_2\delta=1/2$.

Finally, put $v_p(x)=-m<0$.  Then $v_p(\ell)=-m$ and
$v_p(M)=-2m$.  Choose $T=\rho_p$ from
Lemma~\ref{lem:q4-target-prime}, so that $v_p(V(T))=1$.  We obtain
\[
 v_p(F(T))=1-2m\ \ \t{and}\ \ v_p(V(T)F(T))=2-2m.
\]
The product is a norm from the unramified quadratic extension
$E_p/\Q_p$, but $V(T)$ is not.  Hence
\[
 \operatorname{inv}_p\beta(P_p)=\tfrac12
 \ \ \t{and}\ \ \operatorname{inv}_p\delta=0.
\]
This also covers $p=5$.

We have proved \eqref{eq:q4-local-invariants}.  Since $\mathcal X$ is
projective, these points form an adelic point of $\mathcal X$.
Hilbert reciprocity for the constant class $\delta$ gives
\[
 \sum_v\operatorname{inv}_v\beta(P_v)
 =\sum_v\operatorname{inv}_v\delta-\tfrac12+\tfrac12=0.
\]
Constant classes pair trivially with every adelic point.  By
Lemma~\ref{lem:chatelet-brauer}, the constructed point is orthogonal to the
whole of $\operatorname{Br}\mathcal X$.

Lemma~\ref{lem:chatelet-global-point} gives a rational point in the
affine surface \eqref{eq:q4-chatelet}. Thus
\eqref{eq:q4-product-norm} has a rational solution.  The invertible
norm-coordinate changes leading to \eqref{eq:q4-compressed}, followed
by $s=dT$, $y=du$ and $z=v$, give $P(x,s,t,y,z)=0$.
\end{proof}

\subsection{The dyadic case and the explicit polynomial}

\begin{lemma}\label{lem:q4-three-squares}
For $x\in\Q$, we have
\[
 v_2(x)<0\iff
 \exists u,v,w\in\Q\,[8x^2+7=u^2+v^2+w^2].
\]
\end{lemma}

\begin{proof}
By Legendre's three-square theorem, after clearing a square denominator,
a positive rational number is a sum of three rational squares if and
only if it does not have the $2$-adic square class of $7$.
If $x\in\Z_2$, then $7+8x^2\equiv7\pmod8$.
If $v_2(x)=-1$, write $x=u/2$ with $u\in\Z_2^\times$; then
$7+8x^2=7+2u^2\equiv1\pmod8$.
If $v_2(x)=-m$ with $m\ge2$, then
$v_2(7+8x^2)=3-2m$ is odd.  The latter two cases are representable,
and the first is not.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:q-four}]
If $x\notin\Z$ and $x\in\Z_2$, Lemma~\ref{lem:q4-completeness}
makes the first factor of $H$ in \eqref{eq:q4-polynomials} vanish.
If $v_2(x)<0$, Lemma~\ref{lem:q4-three-squares} supplies $t,s,y$ making
the second factor vanish, with $z$ arbitrary.
Conversely, if $x\in\Z$, Lemmas~\ref{lem:q4-soundness} and
\ref{lem:q4-three-squares} show that neither factor can vanish at a
rational tuple.  This proves the required equivalence.

We have $\deg d=\deg(d+2t)=2$ and $\deg A_0=\deg U=4$, so $\deg P\le10$.
The coefficient of $t^8z^2$ in $P$ is $720$, whence $\deg P=10$.
The coefficient of $t^{10}z^2$ in $H$ is $-720$, so $\deg H=12$.
\end{proof}

\section{The mixed quantifier consequence}\label{sec:mixed-prefix}
\setcounter{equation}{0}

\begin{proof}[Proof of Corollary~\ref{cor:mixed-prefix}]
Write $\mathbb N=\{0,1,2,\ldots\}$.
Theorem~\ref{thm:q-four} supplies a fixed polynomial
$H\in\Z[T,U_1,\ldots,U_4]$ such that
\[
 t\notin\Z\iff\exists\boldsymbol u\in\Q^4\,
 [H(t,\boldsymbol u)=0].
\]
Put
\[
 J(t,\boldsymbol u)=H(t,\boldsymbol u)
       \bigg(1+t\sum_{j=1}^4u_j^2\bigg).
\]
Every positive rational number is a sum of four rational squares:
for $r=m/n>0$, apply Lagrange's four-square theorem to $mn$ and divide
the four integers by $n$.
It follows that
\[
 t\notin\mathbb N\iff\exists\boldsymbol u\in\Q^4\,
 [J(t,\boldsymbol u)=0].
\]
Indeed, the second factor has a rational zero exactly when $t<0$.

Fix a nonrecursive recursively enumerable set $\mathcal A\subseteq\mathbb N$
(see \cite[pp.\,140-141]{C80} for the existence).
By \cite[Theorem~1.1]{SunXie}, there is a fixed integer-coefficient
polynomial $P(a,x_1,x_2,x_3,x_4)$ such that, for all $a\in\mathbb N$ we have
\[
 a\in\mathcal A\iff\exists(x_1,x_2,x_3,x_4)\in\Z^3\times\mathbb N\,
 [P(a,x_1,x_2,x_3,x_4)=0].
\]
For each $a\in\mathbb N$, define
\[
 \begin{split}
 G_a(\boldsymbol x,\boldsymbol u)
  ={}&(P(a,\boldsymbol x)u_1-1)
       J(x_4,\boldsymbol u)
       \prod_{i=1}^3 H(x_i,\boldsymbol u).
 \end{split}
\]
Then
\[
 a\notin\mathcal A\iff
 \forall\boldsymbol x\in\Q^4\ \exists\boldsymbol u\in\Q^4\,
 [G_a(\boldsymbol x,\boldsymbol u)=0].
\]
To prove the forward implication, fix $\boldsymbol x\in\Q^4$.
If one of the first three coordinates is not integral, choose a zero of
the corresponding $H$; if $x_4\notin\mathbb N$, choose a zero of $J$.
Otherwise $\boldsymbol x\in\Z^3\times\mathbb N$ and
$P(a,\boldsymbol x)\ne0$, so take $u_1=P(a,\boldsymbol x)^{-1}$.
In every case a factor of $G_a$ vanishes.

If $a\in\mathcal A$, choose an integral tuple in the stated domain with
$P(a,\boldsymbol x)=0$.
For this tuple the first factor is $-1$, and none of the other factors
has a rational zero.  Thus $G_a$ is nonzero for every
$\boldsymbol u\in\Q^4$, proving the reverse implication.
The map $a\mapsto G_a$ is effective, since $H,J,P$ are fixed.
An algorithm for the indicated quantifier prefix would decide
$\mathbb N\sm\mathcal A$, a contradiction.
\end{proof}

\Ack. The author is grateful to Prof. Yong Hu and Dr. Geng-Rui Zhang for
their helpful comments.
This approach was initially motivated by AI's analysis of Daans' paper
\cite{Daans2024}.

\end{document}